\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,top=.92in,bottom=.88in,left=1.04in,right=1.04in,headheight=14pt,headsep=16pt]{geometry}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage{graphicx,xcolor,needspace}
\definecolor{ink}{HTML}{192F39}
\definecolor{linktone}{HTML}{205D64}
\usepackage[colorlinks=true,linkcolor=linktone,citecolor=linktone,urlcolor=linktone]{hyperref}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=5pt]{caption}
\makeatletter
\def\ps@articlehead{\let\@mkboth\@gobbletwo
\def\@oddhead{{\small\itshape\color{ink} What local measurements can certify about a noisy shift}\hfill{\small\thepage}}
\let\@evenhead\@oddhead\def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\hypersetup{pdftitle={What local measurements can certify about a noisy shift},pdfauthor={Mark Gladden - GPT-6.2 Astra Ultra},pdfsubject={Finite quantum-channel identification}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\Ad}{Ad}\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\diag}{diag}\DeclareMathOperator{\sgn}{sgn}
\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathrm M}
\newcommand{\norm}[1]{\lVert#1\rVert}\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\refarx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{What local measurements can certify about a noisy shift}
\author{Mark Gladden - GPT-6.2 Astra Ultra\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\thispagestyle{plain}
{\noindent\Large\bfseries\color{ink} What local measurements can certify about a noisy shift\par}
\vspace{.65em}
{\noindent\large Mark Gladden - GPT-6.2 Astra Ultra\par}
{\noindent\small EQP.ai research laboratory\par}
\vspace{.35em}
\begin{abstract}
Consider a one-site shift on a qubit ring with nearest-neighbor correlated dephasing. For each fixed nonempty set of nonadjacent outputs, one autonomous layer of disjoint local Lindblad evolutions agrees with the noisy shift on the entire observed algebra, even with a quantum reference. At single-spin transverse attenuation \(1/4\), its sitewise generator cost is less than four, yet an omitted single-site observable has operator-norm error two. Nonadjacency is necessary for exact imitation by a single matching layer. For two adjacent outputs a two-pulse Hamiltonian of cost four passes a fixed-ready computational test with probability about \(0.958689\) although a monitored observable still has operator-norm error two. We give necessary shot counts for this fixed experiment and identify the diagonal algebra controlled by randomizing the ready bit. For a different target, a two-qubit SWAP with nontrivial parity dephasing, real single-use tests leave one coherent parameter undetermined. Twelve product configurations, including a phase-sensitive readout, bound the full diamond error of any physical pair channel from the true outcome statistics. The published 72-configuration certificate instead concerns the actual three-input, two-output marginal with a fixed exterior. Neither certificate establishes transport around the ring.
\end{abstract}

\section{The observation question}
Suppose an experimenter has every other output qubit of an even ring. She may prepare the entire ring, entangle it with a reference and measure the available outputs jointly. Does that suffice to tell whether every spin travelled one site or whether disjoint pairs exchanged their spins? In an ideal shift these descriptions agree on the indicated outputs. Each dephasing term acts on a bond, so agreement of single-qubit marginals is not by itself enough to settle the question about joint measurements. A noisy exchange must also fit the generator budget. Our starting point is that the two descriptions can still agree \emph{exactly}, including all observed correlations, within an explicit local generator budget.

There are three different operations to distinguish throughout. The first is a noisy shift of the complete ring. The second is its channel from three input qubits to two adjacent output qubits when the exterior is fixed. The third is a square two-qubit channel, an exchange followed by parity dephasing. It is a component of an imitation of the first operation, \emph{not} an alternative expression for the second. For example, parity dephasing preserves the coherence \(\ket{00}\!\bra{11}\). The actual marginal attenuates it.

Section~\ref{sec:geometry} identifies which monitored outputs one matching layer can imitate, and contrasts the construction with the very-small-budget regime. Section~\ref{sec:classical} tests two adjacent outputs under more general dynamics. It gives an explicit two-pulse channel and a statistical limit that holds even when the input labels are retained. Section~\ref{sec:phase} identifies and then measures the missing phase of the square pair channel. Section~\ref{sec:marginal} explains precisely what the earlier complete certificate for the rectangular marginal proves~\cite{prior}. Appendix~\ref{app:inverse} works out a further distinction that matters when interpreting local data: the largest attenuation of a single Pauli coefficient need not determine the conditioning of its whole local algebra.

\paragraph{Relation to prior work.}
The one-dimensional shift is a standard example in the index theory of locality-preserving automorphisms~\cite{gnvw}. An index statement about a full automorphism is not a test of a mixed output marginal. Partial SWAP and SWAP with collective phase noise already appear together in B\"auml, Das and Wilde~\cite{bdw}, including the parity flip as collective angle \(\pi\). Our use of these gates is to compare the \emph{joint measured algebra} with the missed algebra at the same budget. Limits on information transfer under Hamiltonian control are well established~\cite{ew}. Classical truth tables, complementary fidelities for unitary targets~\cite{hof}, and prepare-and-measure verification of gates~\cite{zeng} likewise precede these examples. Here one target is mixed and rectangular and the other has Choi rank two for nontrivial parity dephasing. The results below give explicit errors or error bounds for the named observation protocols, not a general inference from classical fidelity to quantum fidelity.

\section{The full ring and the monitored set}\label{sec:geometry}
On an \(N\)-site qubit ring, \(N\ge4\), write \(\A_A\) for the algebra on \(A\) tensored with identity elsewhere. Indices are modulo \(N\). We use adjoint (Heisenberg) maps on observables in this section and the next. Our convention is
\begin{equation}\label{eq:model}
 H_r=S E_r,\qquad S(O_i)=O_{i+1},\qquad
 E_r=\exp\!\left[\frac{\log r}{2}\sum_j(\Ad_{Z_jZ_{j+1}}-\id)\right],
 \quad 1\le r<\infty .
\end{equation}
Products of maps act from right to left, and \(\Ad_V(B)=VBV^\dagger\). For a Pauli word let \(t_j=1\) for \(X,Y\), zero for \(I,Z\). Its noise multiplier is
\begin{equation}\label{eq:walls}
 r^{-\#\{j:t_j\ne t_{j+1}\}},
\end{equation}
because the eigenvalue of parity conjugation is \((-1)^{t_j+t_{j+1}}\). In particular, two, not one, crossing bonds attenuate a single transverse spin.

A competitor acts on the same register, without extra transport qubits. Write \(K(t)=\sum_X K_X(t)\), where each term is an integrable onsite or nearest-neighbor adjoint Lindblad generator. The cost of this decomposition is
\begin{equation}\label{eq:budget}
 \tau=\int_0^T\max_i\sum_{X\ni i}\norm{K_X(t)}_{2\to2}\,dt .
\end{equation}
The norm is induced by normalized Hilbert--Schmidt norm on the local algebra. All costs are for the specified realization. A Hamiltonian and dissipator on \emph{one} bond form a single local generator whose actual norm is charged; terms on intersecting, distinct supports are both billed at a shared site. A convention charging separate strengths for the two types of control gives a different question. Resource counts here do not assert minimum implementation cost. In contrast to the Hilbert--Schmidt norm in the budget, observable discrepancies are in operator norm. The diamond norm for state channels is unhalved.

\begin{theorem}[Exact imitation on an independent set]\label{thm:main}
Let \(A\ne\varnothing\) be a fixed set of pairwise nonadjacent sites. There is a time-independent nearest-neighbor Lindblad endpoint \(G_A\), a single layer on disjoint bonds, such that
\[
  G_A|_{\A_A}=H_r|_{\A_A},\qquad \tau=B(r):=\sqrt{\pi^2+4\log^2 r}.
\]
For each \(i\in A\), at the omitted site \(j=i+1\),
\[
  \norm{G_A(Z_j)-H_r(Z_j)}_\infty=2.
\]
In particular \(B(2)=3.433863\ldots<4\), for any ring size.
\end{theorem}

\begin{proof}
Write \(W\) for SWAP, \(P=Z\otimes Z\), and put on each bond \((i,i+1)\) with \(i\in A\) the unit-time generator
\[
 K(B)=i[(\pi/2)W,B]+(\log r)(PBP-B).
\]
The two terms commute. Its endpoint performs a SWAP and mixes the two conjugations \(\id,\Ad_P\) with weights \((1+r^{-2})/2,(1-r^{-2})/2\). Indeed, parity-even and parity-odd operator sectors have dissipative multipliers \(1,r^{-2}\), and \(e^{i\pi W/2}=iW\). In the common eigenbasis \(\ket{00},\ket{11},\ket{\psi_+},\ket{\psi_-}\) of \(W,P\), where \(\ket{\psi_\pm}=(\ket{01}\pm\ket{10})/\sqrt2\), the eigenvalue pairs are \((+,+),(+,+),(+,-),(-,-)\). The matrix units in this basis diagonalize \(K\) orthogonally, with eigenvalues
\[
 i(\pi/2)(w_u-w_v)+(\log r)(p_up_v-1).
\]
The term from the singlet and \(\ket{00}\) attains modulus \(B(r)\), and none is larger. Since the active bonds are disjoint the sitewise maximum is exactly this one norm.

A Pauli word on \(A\) with \(k\) transverse factors has exactly \(2k\) changes of \(t_j\) in \eqref{eq:walls}. Each isolated transverse factor supplies its own two changes, even if another such factor is only two sites away. The exchange layer moves each factor to the right and multiplies each transverse one by \(r^{-2}\). Hence it reproduces the shift and the entire noise multiplier, not merely each one-site marginal. Such words span \(\A_A\). Finally \(G_A(Z_{i+1})=Z_i\), whereas \(H_r(Z_{i+1})=Z_{i+2}\). The two distinct input sites can have opposite computational-basis signs, as the support diagram in Figure~\ref{fig:geometry} illustrates.
\end{proof}

\begin{figure}[!htb]
\centering
\includegraphics[width=.98\linewidth]{figures/monitored-sites.pdf}
\caption{Heisenberg dependencies on a six-site ring. Follow an output observable down to its input site; the arrows show support, not the direction of state transport. On the monitored sites the two maps also have identical attenuation. The image of the omitted observable \(Z_1\) is \(Z_2\) under the target but \(Z_0\) under the matching layer. Other unmonitored dependencies are suppressed.}
\label{fig:geometry}
\end{figure}

Identical restrictions mean identical state channels from the full input to \(A\). Tensoring with an identity leaves them identical. No endpoint protocol, however many times it uses this same reduced channel, can distinguish the pair by observing only \(A\). The quantifiers matter: \emph{each fixed \(A\) admits a competitor}, not one competitor for all choices of \(A\). If \(O\) is within \(\eta\) in operator norm of an observable on \(A\), unital contractivity bounds the difference on \(O\) by \(2\eta\); this argument also permits a reference. For unequal nonnegative bond rates \(\theta_j\) in place of \((\log r)/2\) in \eqref{eq:model}, the construction sets the dissipative coefficient on bond \((i,i+1)\) to \(\theta_{i-1}+\theta_i\). Each transverse factor still receives its two original boundary contributions and the cost is the largest of the corresponding single-bond norms.

\begin{corollary}[Exactly which outputs one layer can imitate]\label{cor:matching}
Allow arbitrary physical channels in a tensor product over a single matching of adjacent pairs and the remaining single sites. Agreement with \(H_r\) on \(\A_A\) requires \(A\) to be independent. At available budget \(B(r)\) or greater this condition suffices.
\end{corollary}
\begin{proof}
The image of \(Z_i\) is supported on the block containing \(i\). Equality to \(Z_{i+1}\) requires this block to contain \(i+1\). Two adjacent monitored sites would force two overlapping matching edges. In fact, if \(D=G(Z_i)\) is on a block disjoint from \(i+1\), the independent \(\pm1\) eigenvalues of \(Z_{i+1}\) give \(\norm{D-Z_{i+1}}_\infty=1+\norm D_\infty\). For sufficiency use Theorem~\ref{thm:main}, or the identity for empty \(A\).
\end{proof}

\paragraph{Two useful changes of budget.}
For any \emph{proper contiguous} interval of \(m\) outputs one can cycle its \(m\) sites together with their next neighbor, returning the last site to the first. The resulting permutation \(C\) agrees with \(S\) on the whole interval algebra. Since \(E_r\) preserves support, \(CE_r\) agrees there with \(H_r\). Realizing \(C\) by \(m\) successive SWAPs and separately scheduling the noise gives sufficient cost \(m\pi+2\log r\). Each SWAP costs \(\pi\) by its commutator spectrum and each site meets two noise bonds of norm \(\log r\). Thus the matching criterion is not a criterion for arbitrary depths.

Conversely, if \(\tau<1\), one output already separates the target from \emph{every} allowed comparator. For a one-site \(Z_i\), disjoint adjoint terms annihilate it because they annihilate their local identity. Since \(\|A\|_\infty\le\sqrt d\,\|A\|_{2,\mathrm{norm}}\) and \(\|Z_i\|_{2,\mathrm{norm}}=1\),
\(\norm{K_X(t)Z_i}_\infty\le2\norm{K_X(t)}_{2\to2}\) on an intersecting support of dimension at most four. For the adjoint of a state evolution the integral identity \(G_T-\id=\int_0^T G_t K(t)\,dt\), where \(G_t\) is the adjoint endpoint up to \(t\), and unital contractivity give \(\norm{G_T(Z_i)-Z_i}_\infty\le2\tau\). Prepare \(Z_i=+1,Z_{i+1}=-1\). The target gives minus with certainty, the competitor with probability at most \(\tau\). For instance \(\tau=2-2\log2\) gives an all-minus probability for seven independent shots of at most \(0.03279\). This is an ideal speed test, not a test of an index. A single SWAP of cost \(\pi\) already defeats it.

\section{Two adjacent classical outputs}\label{sec:classical}
Use three successive sites \(0,1,2\). Prepare \(\ket{0bc}\) with \(b,c\) independent fair bits and the exterior in a fixed product computational state. Read the two bits at outputs \(0,1\), and accept when both equal \(b,c\) in that order. The noise in \eqref{eq:model} fixes the full diagonal algebra, so the target always passes. This experiment uses four preparations with the same readout. Site \(0\) is the \emph{ready bit}.

\paragraph{One layer versus two.}
For a fixed matching layer at least one measured output is in a block that omits its requested input. That input is fair and independent of the block state, so the probability of getting this output right is \(1/2\), irrespective of correlations between the outputs. The probability of getting both right cannot be larger. A full SWAP of sites 0 and 1 attains \(1/2\). By contrast, successive state unitaries \(e^{-i\theta_1 W_{01}}\), \(e^{-i\theta_2 W_{12}}\) cost \(2(\theta_1+\theta_2)\) for nonnegative angles. With ready bit zero, the probabilities for \(bc=00,01,10,11\) are respectively \(1,\sin^2\theta_2,\sin^2\theta_1,\sin^2\theta_1\sin^2\theta_2\): on unequal bits only the SWAP branch of the corresponding partial SWAP transfers the bit. Thus angles \((1,1)\) give cost four and mean success approximately \(0.729379\). Simultaneous complement of all bits commutes with these SWAPs, so the same average holds with an independently uniform ready bit. Neither the one-layer upper bound nor the two-SWAP success is an upper bound on the unrestricted class.

\begin{theorem}[Two-pulse transfer on fixed classical inputs]\label{thm:pulses}
At \(r=2\) there is a fixed unitary Lindblad endpoint of cost four with acceptance
\begin{equation}\label{eq:p}
 p_0=\frac{(1+\sin(4/3))(1+\sin^2(4/3))}{4}
       =0.9586888088\ldots .
\end{equation}
It has \(\norm{G(Z_0)-H_2(Z_0)}_\infty=2\).
\end{theorem}
\begin{proof}
Use state unitary \(U=e^{-ih_2}e^{-ih_1}\) with the two successive unit-time Hamiltonians
\[
 h_1=\alpha Y_0 Z_1,\qquad h_2=\beta W_{12}-(\pi/4)Y_0 .
\]
Its Heisenberg map is \(G(B)=U^\dagger B U\). A Hermitian commutator has spectral-diameter cost by diagonalization on matrix units. In \(h_2\) the readout rotation and partial SWAP are on disjoint supports. The cost of the displayed two-pulse realization is
\begin{equation}\label{eq:pulsebudget}
 2|\alpha|+\max\{2|\beta|,\pi/2\}.
\end{equation}
The angles \(\alpha=2/3,\ \beta=4/3\) give four. Neither prior knowledge of the random bits nor a free final change of basis is used.

With \(Z_1=(-1)^b\), the ready qubit becomes
\(\cos\alpha\,\ket0+(-1)^b\sin\alpha\,\ket1\) after pulse one. The second pulse rotates it so that its probability of reporting \(b\) is \(t=(1+\sin2\alpha)/2\). The other two qubits are still in product with the ready qubit. If \(b=c\) their exchange never spoils the second output. If \(b\ne c\) that output is correct only in the SWAP branch, of probability \(v=\sin^2\beta\). The two equal inputs therefore have conditional success \(t\) and the two unequal inputs \(tv\), giving \(t(1+v)/2\) on average.

The pulse on sites \(1,2\) commutes with \(Z_0\). The onsite rotation sends \(Z_0\) to \(X_0\) in the adjoint picture, whence
\[
 G(Z_0)=\cos(2\alpha)X_0+\sin(2\alpha)Z_0Z_1 .
\]
In the \(Z_1=z\) eigenspace this is a traceless qubit observable with eigenvalues \(\pm1\). The target observable there is \(zI\), so the largest discrepancy is two. With \(z=1\), a product input suffices: take the ready qubit in \((I-\cos(2\alpha)X-\sin(2\alpha)Z)/2\). This state never appears among the four preparations. The benchmark uses \(r=2\); changing \(r\) does not affect the tested truth table or \(H_r(Z_0)=Z_1\).
\end{proof}

Changing just the ready bit to one exchanges the first-output probabilities \(t\) and \(1-t\). Uniformly randomizing it changes this channel's success to \((1+v)/4\approx0.486166\), not a class-wide limit. At \(\alpha=\pi/4,\beta=\pi/2\), the fixed-ready test is passed perfectly with the same norm-two discrepancy, but its cost \(3\pi/2\) exceeds four. No budget-four perfect endpoint or strict uniform upper bound below one is implied by these constructions.

For context, optimizing only these two angles changes \eqref{eq:p} little. Restrict to nonnegative angles: reducing \(\alpha>\pi/4\) to \(\pi/4\), or \(\beta>\pi/2\) to \(\pi/2\), cannot reduce success. With \(\beta\le\pi/4\) success is at most \(3/4\). In the rest of the rectangle one may increase \(\beta\) to \(\min\{2-\alpha,\pi/2\}\), and increase \(\alpha\) along its constant-\(\beta\) plateau to \(2-\pi/2\). The remaining segment is \(\beta=2-\alpha\), \(2-\pi/2\le\alpha\le\pi/4\). The log-success derivative there is
\[
 2\tan(\pi/4-\alpha)-\frac{\sin(2\beta)}{1+\sin^2\beta}.
\]
It decreases strictly: the first term decreases, and the positive quotient increases as \(\beta\) decreases on this interval. Its endpoint signs are opposite. The unique root at \(\alpha\simeq0.66781507\) gives success \(0.9586907\ldots\) \emph{within this family}. The statistical result below uses the explicit rational angles, not this maximizer.

\subsection{A test that keeps every input label}
Suppose the experiment is repeated a fixed number \(n\) of times with ideal, independent preparations and independent uses of the same channel. Each transcript records both chosen and measured bits. A decision can depend on \emph{which} inputs appeared even when every shot was correct.

\begin{proposition}[Necessary sample size]\label{prop:shots}
In this experiment, target acceptance at least \(0.95\) and false acceptance at most \(0.05\) uniformly over budget-four local Lindblad evolutions require at least 70 shots. If target acceptance must be one, at least 72 are necessary.
\end{proposition}
\begin{proof}
Compare the target \(T\) with just the allowed endpoint \(Q\) of Theorem~\ref{thm:pulses}. On target-supported transcripts the ratio of their probabilities \(Q/T\) is \(t^n v^k\), where \(k\) is the number of unequal input pairs. This follows by multiplying the conditional success probabilities, since both laws have the same uniform input probabilities. Under \(T\) the mass with \(k\) unequal pairs is \(w_k=2^{-n}\binom nk\). It never helps to accept an erroneous transcript, which has zero target mass. To minimize false acceptance with power \(\eta\), fill target mass \(\eta\) starting with the lowest ratio. Because \(0<v<1\), these ratios occur at the largest \(k\). Choose \(k_0\) such that \(\sum_{k>k_0}w_k<\eta\le\sum_{k\ge k_0}w_k\), and put \(s=(\eta-\sum_{k>k_0}w_k)/w_{k_0}\). The smallest false-positive probability against this one channel is
\begin{equation}\label{eq:frontier}
 F_n(\eta)=t^n\!\left(\sum_{k>k_0}w_k v^k+s w_{k_0}v^{k_0}\right).
\end{equation}
Indeed, moving any accepted target mass to a smaller ratio saves false-positive mass, and randomized acceptance at the boundary realizes the expression. In particular \(F_n(1)=p_0^n\).
\[
\begin{array}{lrr}
 & \text{last value above }0.05 & \text{next value}\\
 \eta=0.95 & F_{69}(0.95)\approx0.05010228 & F_{70}(0.95)\approx0.04802329\\
 \eta=1    & p_0^{71}\approx0.05001655 & p_0^{72}\approx0.04795030
\end{array}
\]
For a rational check of the strict comparisons, enclose \(\sin(4/3)\) between the alternating Taylor sums through powers \(19\) and \(21\), set \(t=(1+\sin(4/3))/2,\ v=\sin^2(4/3)\), and substitute the two endpoints in the positive sum \eqref{eq:frontier}. For \(\eta=19/20\) the binomial cutoff and fractional weight are rational and independent of the sine. The optimum cannot increase with \(n\), as a test may discard the last shot. This proves the necessary counts.
\end{proof}
Figure~\ref{fig:shots} shows the threshold crossings and contrasts the two exhibited budget-four controls. These counts suffice against \(Q\) alone. No number of shots has been shown sufficient against the whole budget-four class by this argument. Changing the randomization, the measurement or the stopping rule changes the statistical experiment. No robustness to preparation or readout error is assumed.

\begin{figure}[!htb]
\centering
\includegraphics[width=.99\linewidth]{figures/classical-controls.pdf}
\caption{Two classical diagnostics. (A) Changing the ready-bit distribution sharply lowers the two-pulse example's success but leaves the equal-angle partial SWAPs unchanged. The points are explicit constructions, not upper bounds. (B) For the fixed-zero test, the minimum false acceptance against the two-pulse example drops below \(0.05\) at 70 or 72 shots, depending on required target acceptance. Only integer shot counts are defined.}
\label{fig:shots}
\end{figure}

\subsection{What randomizing the ready bit recovers}
Now let all eight computational triples \(x=(u,b,c)\) occur uniformly and put \(f(x)=(b,c)\). Let \(\Lambda:\M_8\to\M_4\) be any physical state channel, including one obtained with a fixed exterior input. Write \(\epsilon\) for the average probability of not seeing \(f(x)\). For every diagonal output \(D=\diag(d_y)\) of norm at most one, put \(B_D=\diag(d_{f(x)})\).
\begin{proposition}\label{prop:diagonal}
\(\norm{\Lambda^\dagger(D)-B_D}_\infty\le\min\{2,\,2\sqrt{8\epsilon}\}\).
\end{proposition}
\begin{proof}
Take a Stinespring isometry \(V\ket{x}=\sum_y\ket y v_{yx}\). For \(C=(D\otimes I)V-VB_D\), orthogonality of the output basis gives
\[
 \norm C_{\rm F}^2=\sum_{x,y}|d_y-d_{f(x)}|^2\norm{v_{yx}}^2
 \le4\sum_x\sum_{y\ne f(x)}\norm{v_{yx}}^2=32\epsilon .
\]
The error \(V^\dagger C\) has norm at most \(\norm C_{\rm F}\), and at most two by contractivity.
\end{proof}
Proposition~\ref{prop:diagonal} thus gives exact action of the diagonal output algebra at zero classical error \emph{on coherent inputs too}. It says nothing about transverse output observables or what error every budget-four competitor must have.

\section{A phase-sensitive test for the noisy exchange}\label{sec:phase}
For the remainder we specify channels in the state picture, using a dagger for the Heisenberg adjoint. The exchange layer in Theorem~\ref{thm:main} uses the two-qubit channel
\begin{equation}\label{eq:pair}
 \mathcal T_a=\Ad_W\mathcal D_a,\qquad
 \mathcal D_a(\rho)=\frac{1+a}{2}\rho+\frac{1-a}{2}P\rho P,\quad
 P=Z\otimes Z,\quad a=r^{-2}.
\end{equation}
For \(0<a<1\) its Kraus span after undoing the output permutation is \(\operatorname{span}\{I,P\}\); at \(a=1\) it is only \(\operatorname{span}\{I\}\). We first exhibit a coherent error invisible to real experiments, then prove exactly what additional information identifies the target among \emph{all} pair channels. Here and below, physical means completely positive and trace preserving (CPTP).

\subsection{One free phase}
Set \(\Pi_\pm=(I\pm P)/2\). For \(z=a+ib,\ |z|\le1,\ 0<a\le1\), define
\begin{align}
 \mathcal C_z(\rho)&=\Pi_+\rho\Pi_++\Pi_-\rho\Pi_-
                    +z\Pi_+\rho\Pi_-+\bar z\Pi_-\rho\Pi_+,\notag\\
 \mathcal T_z&=\Ad_W\mathcal C_z .\label{eq:fiber}
\end{align}
Indeed \(\mathcal C_z=\Ad_{\exp(iP\arg(z)/2)}\mathcal D_{|z|}\), so it is physical. This is a parity example of standard dephasing-channel structure~\cite{deph}.

\begin{proposition}[Real data and true error]\label{prop:phase}
A single use of any \(\mathcal T_z\) in \eqref{eq:fiber} yields the same probability as \(\mathcal T_a\) for every preparation and effect that are real in the computational basis. Yet
\[
 \norm{\mathcal T_z-\mathcal T_a}_\diamond
 =\norm{\mathcal T_z^\dagger-\mathcal T_a^\dagger}_{\infty\to\infty}=|b|.
\]
At \(a=1/4\) every member has a one-bond realization of cost below four. The unitary members have realizations of cost \(\pi\) and distance \(\sqrt{15}/4\) from the target.
\end{proposition}
\begin{proof}
The difference \(\mathcal C_z-\mathcal D_a=(ib/2)[P,\cdot]\) sends a real symmetric input to a purely imaginary antisymmetric matrix. Real SWAP preserves this property and any real symmetric effect has zero trace pairing with the difference. The argument concerns one use and does not assert that coherent repeated uses remain invisible. Left and right multiplication by a unitary have completely bounded trace norm one, proving the upper bound \(|b|\), also valid for the adjoint in operator norm. The difference of adjoints at \(X\otimes I\) is \(bZ\otimes Y\), whose expectation on \(\ket0\otimes\ket{+Y}\) is \(b\). This product input and a norm-one observable give both lower bounds.

For the cost write \(\gamma=-\log|z|/2,\ \theta=|\arg z|/2,\ s=\sgn b\) (take \(s=1\) at \(b=0\)). Use the state generator on a single bond
\[
 \mathcal L(\rho)=-i[h,\rho]+\gamma(P\rho P-\rho),\qquad
 h=s\big((\pi/2)W-\theta P\big).
\]
All summands commute as superoperators, and \(e^{-ih}\) is \(W\exp(is\theta P)\) up to phase. The cross-parity coherences are multiplied by \(e^{-2\gamma}=|z|\), giving \eqref{eq:fiber}. The common eigenbasis from Theorem~\ref{thm:main} shows one within-parity gap of size \(\pi\). The cross-parity gaps have sizes \(2\theta\), \(\pi-2\theta\), accompanied by real part \(-2\gamma\) in the generator. Thus its exact Hilbert--Schmidt operator norm is
\[
 \max\left\{\pi,\sqrt{4\gamma^2+4\theta^2},
                  \sqrt{4\gamma^2+(\pi-2\theta)^2}\right\}
 \le\sqrt{\pi^2+\log^2 a}.
\]
We used \(|z|\ge a\) and \(0\le\theta<\pi/4\). At \(a=1/4\) this upper bound is \(B(2)\). On the boundary \(|z|=1\) it is the exact maximum of the three gap sizes, namely \(\pi\), that should be charged. The distance then follows from \(|b|=\sqrt{1-a^2}\).
\end{proof}

Figure~\ref{fig:phase} shows the indistinguishable chord, together with the two different attenuation patterns tested in this section and the next.

\begin{figure}[!htb]
\centering
\includegraphics[width=.99\linewidth]{figures/phase-and-targets.pdf}
\caption{What the phase test resolves. (A) The disk is \(|z|\le1\). Real one-use tests at \(a=1/4\) leave the full vertical chord; the additional signed expectation \(y=-\operatorname{Im}z\) selects the marked target when \(y=0\). (B,C) Entries multiply \(\ket{u}\!\bra{v}\), with rows and columns ordered by parity. After undoing SWAP, the square pair preserves both within-parity blocks. The rectangular ring target, after discarding the ready input, preserves only the diagonal at full strength.}
\label{fig:phase}
\end{figure}

\Needspace{15\baselineskip}
\subsection{Twelve product configurations}
Let \(\Gamma\) be an arbitrary pair channel. Relabel the outputs to work with \(F=\Ad_W\Gamma\) and target \(\mathcal D_a\); this relabeling requires no physical pulse. All output labels below refer to the relabeled channel. Use independent uniform signs \(s_0,s_1\in\{-1,1\}\) in each row of Table~\ref{tab:settings}. Lowercase \(x,y\) denote measured signed expectations, and a prime denotes an output sign.

\begin{table}[!hb]\centering\small\renewcommand{\arraystretch}{1.18}
\caption{Each row specifies four input/readout configurations, one for each choice of the input signs. The second row supplies two statistics from the same outcomes. In the last row only the second output is measured. These are configurations, not shots.}\label{tab:settings}
\begin{tabular}{@{}lll@{}}\toprule
Input basis & Output basis & Statistics recorded\\ \midrule
\(Z,Z\)&\(Z,Z\)& \(F_Z=\Pr[(s_0',s_1')=(s_0,s_1)]\)\\
\(X,X\)&\(X,X\)& \(F_P=\Pr[s_0's_1'=s_0s_1],\quad x=\mathbb E(s_1s_1')\)\\
\(Z,X\)&\(I,Y\)& \(y=\mathbb E(s_0s_1s_1')\)\\ \bottomrule
\end{tabular}
\end{table}

For the target the four statistics are \(1,1,a,0\). For \(\mathcal T_{a+ib}\), the first three remain unchanged and \(y=-b\). To prove that these statistics constrain channels \emph{outside} this family as well, introduce the normalized Choi state \(J=(\id\otimes F)(\proj{\Phi})\), where \(\ket\Phi=\sum_{j=0}^3\ket j\ket j/2\). Write \(\ket{v_B}=(I\otimes B)\ket\Phi\). Matrix elements use the input-first convention
\[
 \Tr[(B^{\mathsf T}\otimes D)J]=\tfrac14\Tr[D F(B)] .
\]
Put \(A=X\otimes X\), and introduce the commuting projections
\[
 P_Z=\sum_j\proj{j,j},\quad P_X=(I+A^{\mathsf T}\otimes A)/2,\quad
 P_c=P_ZP_X=\proj{v_I}+\proj{v_P}.
\]
Indeed \(A\otimes A\) simultaneously complements both bits of each word in both registers. The equal-word subspace is invariant, and its \(+1\) eigenspace pairs the four words in two complementary orbits. Their symmetric sums span precisely \(v_I,v_P\). Computational inputs and effects give \(\Tr(P_ZJ)=F_Z\). The signed parity correlation in the second row gives \(\Tr(P_XJ)=F_P\).

For the remaining data define
\[
 Q_x=(I\otimes X)^{\mathsf T}\otimes(I\otimes X),\quad
 Q_y=(Z\otimes X)^{\mathsf T}\otimes(I\otimes Y),\quad
 Q_r=P^{\mathsf T}\otimes I_4 .
\]
The same Choi identity and the uniform signs show that their means are \(x,y,0\), respectively. In the last equality trace preservation gives \(\Tr_{\rm out}J=I_4/4\). Each \(Q\) preserves the code \(\operatorname{ran}P_c\) and, being Hermitian, commutes with \(P_c\). To check signs explicitly, \(B^{\mathsf T}\otimes D\) acts on \(v_L\) as \(v_{DLB}\). Thus \(Q_r\) exchanges \(v_I,v_P\), \(Q_x\) acts by \(+,-\), and \(Q_yv_I=-iv_P,\ Q_yv_P=iv_I\). In that order their restrictions \(Q_r,Q_x,Q_y\) are \(\sigma_x,\sigma_z,-\sigma_y\).

\begin{theorem}[Exact and robust identification of the pair]\label{thm:cert}
Among arbitrary CPTP \(\Gamma\), the data \(F_Z=F_P=1,\ x=a\) characterize exactly the family \(\mathcal T_{a+ib}\), \(a^2+b^2\le1\). Adding \(y=0\) identifies \(\mathcal T_a\). More generally let
\[
 \delta=\min\{1,\,2-F_Z-F_P\},\qquad e_x=|x-a|,\quad e_y=|y|.
\]
For the true probabilities and expectations in Table~\ref{tab:settings},
\begin{equation}\label{eq:robust}
 \norm{\Gamma-\mathcal T_a}_\diamond
 \le \min\!\left\{2,\ 
 4\left(2\sqrt\delta+
  \sqrt{\delta^2+(e_x+\delta)^2+(e_y+\delta)^2}\right)\right\}.
\end{equation}
\end{theorem}

\begin{proof}
If both projectors have mean one then positivity confines \(J\) to their intersection. On that two-dimensional subspace its trace is one. Trace preservation and \(x=a\) fix its \(\sigma_x,\sigma_z\) means to \(0,a\). The matrix is consequently
\[
 J|_{\rm code}=\tfrac12
 \begin{pmatrix}1+a&-ib\\ ib&1-a\end{pmatrix},\qquad a^2+b^2\le1 .
\]
The inequality is the determinant test. By applying the Choi definition to \((ib/2)[P,\cdot]\), the extra off-diagonal entries are exactly the difference between \(\mathcal C_{a+ib}\) and \(\mathcal D_a\). This proves both inclusion directions and \(y=-b\).

For general \(J\), put \(q=1-\Tr(P_cJ)\). The commuting projection inequality \(I-P_c\le I-P_Z+I-P_X\) gives \(q\le\delta\). Project a purification of \(J\) without renormalizing. Writing it as a sum of orthogonal retained and discarded components of squared lengths \(1-q,q\), the trace norm between its rank-one density operator and the projected density operator is \(\sqrt{4q-3q^2}\); diagonalizing the resulting two-by-two matrix proves this formula, also at the endpoints. Partial trace is contractive, so
\[
 \norm{J-P_cJP_c}_1\le2\sqrt q .
\]
Write \(P_cJP_c=((1-q)I+\boldsymbol r\cdot\boldsymbol\sigma)/2\) in the code basis. Cross terms between code and complement do not contribute to the three \(Q\)-means. The outside positive block has trace \(q\); each \(Q\) has norm one. Comparing with the measured means gives
\[
 |r_x|\le q,\qquad |r_y|\le e_y+q,\qquad |r_z-a|\le e_x+q.
\]
The trace norm between this unnormalized block and \(J(\mathcal D_a)\) is
\(\max\{q,|\boldsymbol r-(0,0,a)|\}\), by its two eigenvalues. It is bounded by the square root in \eqref{eq:robust} with \(q\) in place of \(\delta\). Adding the leakage cost and using monotonicity bounds the normalized Choi trace difference.

For a difference of physical channels on input dimension \(d\), the full diamond norm is at most \(d\) times this trace difference~\cite{wat}. Explicitly a pure input and reference state of Schmidt rank at most \(d\) is \((B\otimes I)\ket{\Phi_d}\) with \(\norm B_\infty^2\le d\), allowing an isometry on the reference. Sandwiching the normalized Choi difference by \(B,B^\dagger\) gives the bound, and a pure input suffices for a channel difference. Here \(d=4\). Unitary output relabeling preserves the norm, and two channels have mutual distance at most two.
\end{proof}

The theorem does not presume that the competitor is unital, has two Kraus operators or arises from a particular generator. The bound also controls its unamplified adjoint operator norm by duality. It gives a deterministic function of \emph{true} probabilities. Finite-shot use would require simultaneous confidence limits and trusted preparation/readout; twelve configurations do not constitute such a statistical analysis.

Complete positivity cannot simply be dropped. For \(a=1/4\) consider the trace-preserving linear map after relabeling
\[
 F_{\rm s}=\mathcal D_a+\tfrac18(\Ad_{X\otimes I}-\Ad_{I\otimes X}) .
\]
The two flips each always fail the ZZ test and always pass the XX parity test; both preserve the tested second \(X\) correlation and have zero \(ZX,Y\) moment. Thus the signed correction cancels in all four statistics. Yet its adjoint on \(Z\otimes I\) changes by \(-Z\otimes I/4\). The Choi vectors of the two flips are mutually orthogonal and orthogonal to \(v_I,v_P\), so the normalized Choi matrix has eigenvalue \(-1/8\). This is not a physical counterexample. It identifies exactly why an argument using positivity cannot be applied after formal noise inversion.

\section{The actual marginal and the fixed exterior}\label{sec:marginal}
The pair certificate of Section~\ref{sec:phase} applies to a component of the imitation channel. To see what changes for the ring target, restrict \eqref{eq:walls} to two adjacent outputs. A diagonal Pauli has zero walls. A Pauli with one or two transverse factors has exactly two walls, even when both sites are transverse. Consequently the shifted source of the two outputs is precisely the input pair \((1,2)\). A matrix unit \(\ket y\!\bra z\) on that pair expands into Paulis transverse exactly where the words differ. Thus the target discards the ready input and multiplies \emph{every} off-diagonal matrix unit on the two retained inputs by \(a=r^{-2}\). Writing \(U\) for the discarded qubit, this state channel is
\begin{equation}\label{eq:rect}
 \mathcal R_a(\rho)=\left[a\,\id+(1-a)\Delta_Z\right](\Tr_U\rho),\qquad
 \Delta_Z(\sigma)=\sum_{y=0}^3\proj y\,\sigma\,\proj y .
\end{equation}
As Figure~\ref{fig:phase}C illustrates, the multiplier outside the diagonal is uniform. This channel is neither a product of two independent single-spin dephasers nor the parity-dephasing exchange \(\mathcal T_a\). For the unknown full channel \(\Lambda\), outputs \(B=\{0,1\}\) and input window \(V=\{0,1,2\}\), the object compared to \eqref{eq:rect} is
\[
 G_\omega(\rho)=\Tr_{B^c}\Lambda(\rho\otimes\omega_{V^c}).
\]
The preparation \(\omega_{V^c}\) is fixed and independent of \(\rho\).

\paragraph{The previous finite certificate.}
Gladden~\cite[Theorem 1 and Secs.~3--5]{prior} gives a full diamond-norm certificate for this rectangular channel, with no structural promise on \(G_\omega\) beyond CPTP. We recall it to specify the endpoint of the comparison, \emph{not} as a new result here. For three-bit input \((u,y)\), let \(p(o\mid u,y)\) be the measured computational transition probabilities. In the normalized, input-first Choi state \(J\), relabel the basis \(\ket{u,y,o}\) as \(\ket{u,y,o\oplus y}\) by a unitary \(D\). The third label is now a syndrome. Put \(C=8\Tr_{\rm syndrome}(DJD^\dagger)\), partitioned into \(2\times2\) blocks \(C_{yz}\) indexed internally by \(u,v\). Set \(M_{yy}=R_{yy}=0\) and, off diagonal,
\[
 M_{oy}=\sqrt{p(o\mid0,y)+p(o\mid1,y)},\qquad
 R_{yz}=\norm{C_{yz}-aI_2}_\infty,\qquad
 d=\min\{1,\max_y\textstyle\sum_o M_{oy}^2\}.
\]
Then \(\norm{G_\omega-\mathcal R_a}_\diamond\le\min\{2,2\norm M_\infty+d+\norm R_\infty\}\), including an arbitrary finite quantum reference. Here the matrix norms are spectral norms. Joint \(XX\) readout on all \(4^3=64\) products of \(\ket0,\ket1,\ket{+X},\ket{+Y}\) determines the six complex off-diagonal blocks, which have 48 real coefficients. Joint \(ZZ\) readout on the eight computational preparations supplies \(M\). Thus 64 \emph{distinct preparations} serve 72 \emph{configurations}; neither number counts shots. The all-syndrome reduction is essential at nonzero leakage. The earlier paper proves this bound, gives an attained one-block coherence example and a calibration and confidence analysis. Appendix~C of that paper gives a distinct ambiguity: for product inputs, making the discarded qubit real can hide a phase even if one varies the retained input and readout. The present square-channel ambiguity instead concerns a pair with no discarded input.

\paragraph{Why the conclusion stops at the prepared exterior.}
Changing a fixed exterior state changes the compression of an arbitrary channel. For example, the prior paper's Appendix~D gives two physical branches averaging to \(\mathcal R_{1/4}\) and an exterior bit selecting the branch. A maximally mixed selecting bit makes the compressed channel exactly right, even with a reference. A fixed selecting bit instead gives a product-input trace error of \(1/2\). This example is about identifiability, with no local generator cost asserted. Appendix~E of the same paper gives a separate conditional statement for nearest-neighbor dynamics: if the integrated sum of generator norms on the two crossing bonds has an \emph{independently justified} upper bound \(\beta\), a fixed-exterior diamond bound \(\varepsilon\) yields a spectator-uniform reduced-output bound \(\min\{2,\varepsilon+8\beta\}\). Using only cost four gives the valid but uninformative choice \(\beta=8\). A good marginal certificate therefore does not prove complete-register transport. No index obstruction, full-class optimality result, or end-to-end certificate for such dynamics is claimed here.

\section{Discussion}
The experiment that observes every second output fails for a stronger reason than lack of precision: its complete accessible channel can be exactly right while the next spin is maximally wrong. Enlarging the monitored set to adjacent sites defeats a single matching layer, but classical data with a fixed ready state then leave a different ambiguity, already at two pulses. Uniformly varying that state controls a well-specified diagonal algebra. To pass from diagonal data to a complete channel norm requires information about phases \emph{and} a choice of which channel is being tested. For the square exchange, the remaining uncertainty has the simple form of one logical Bloch coordinate. For the true rectangular marginal, it takes a different reconstruction, and even that result controls one fixed exterior. The unrestricted optimal acceptance of the two-output classical challenges at budget four remains open here.

\appendix
\section{Conditioning of the full algebra on a measured interval}\label{app:inverse}
A local Pauli-basis expression for the target noise is also useful for interpreting a measured error. It is tempting to correct every coefficient and then treat the worst single correction as the worst error on all local observables. Even on two sites these constants differ. We give the exact finite-interval calculation, independent of any dynamical obstruction. Signed inversion of Pauli noise and cancellation of coincident error terms are established techniques~\cite{vdb,sch}.

Let a proper contiguous interval \(I\) contain \(m\) qubits. For commuting bond strengths \(\theta_e\ge0\) finite in \eqref{eq:model}, both the noise and its linear inverse preserve the interval algebra by \eqref{eq:walls} with individual weights \(e^{-2\theta_e}\). On this algebra the crossing bonds act as \emph{single-site} \(Z\)'s at the ends. Label the masks for the \(m+1\) local conjugations by binary vectors
\[
 s_0=e_1,\quad s_j=e_j+e_{j+1}\ (1\le j<m),\quad s_m=e_m .
\]
For \(m=1\) the two endpoints label two copies of the same mask. Use \(Z^s=\bigotimes_i Z^{s_i}\). Put \(r_e=e^{2\theta_e}\), \(h_e=(r_e+1)/2,\ l_e=(r_e-1)/2\). The inverse restricted to \(I\) is
\begin{equation}\label{eq:inv}
 E_I^{-1}=\prod_e(h_e\,\id-l_e\Ad_{Z^{s_e}})
 =\sum_x c_x\Ad_{Z^x},\qquad
 c_x=\sum_{\oplus_{e\in B}s_e=x}(-1)^{|B|}
                \prod_{e\notin B} h_e\prod_{e\in B} l_e .
\end{equation}
Indeed the even and odd eigenvalues of each factor are \(1,r_e\).

\begin{proposition}[Exact interval constant]
The common induced operator norm and diamond norm of \(E_I^{-1}\) are \(C_I=\sum_x|c_x|\). The upper bound \(C_I\le\prod_e r_e\) is exact precisely when every binary dependence on the active masks (\(l_e>0\)) uses an even number of them.
\end{proposition}
\begin{proof}
The conjugations in \eqref{eq:inv} have both norms one. The input \(\proj{+}^{\otimes m}\) is taken to the signed mixture of orthogonal product \(X\)-basis projectors onto \(\ket{\chi_x}=Z^x\ket+^{\otimes m}\), with eigenvalues \(c_x\). This attains the trace norm bound without a reference. The observable \(\sum_x\sgn(c_x)\proj{\chi_x}\) has norm at most one, and evaluating its inverse image in \(\ket+^{\otimes m}\) attains the same sum. Finally \(\prod_e r_e=\prod_e(h_e+l_e)\) sums the absolute values \emph{before} combining equal masks. All active summands have positive magnitude. Two subsets reaching the same mask have opposite signs precisely when their symmetric difference is an odd dependence. Such a pair gives strict cancellation; without any such pair, no coefficient cancels.
\end{proof}

For uniform \(r_e=r\), write \(M=m+1,\ h=(r+1)/2,\ l=(r-1)/2\). The masks span all \(m\) coordinates and their sum vanishes, so the only nonzero dependence contains all \(M\) masks. Hence the two subsets in each coefficient are complements. At odd \(m\) their signs coincide and \(C_I=r^{m+1}\). At even \(m\), pairing each subset of size \(k<M/2\) with its complement gives
\[
 C_I=\sum_{k=0}^{(M-1)/2}\binom Mk
           (h^{M-k}l^k-h^kl^{M-k}).
\]
For comparison, the binary transverse pattern starts and ends at zero outside a proper interval. The maximum number of walls is the largest even integer at most \(m+1\), attained by alternating inside the interval. Thus the largest individual Pauli amplification is \(r^{2\lfloor(m+1)/2\rfloor}\). At \(m=r=2\) the four coefficients are \(13/4,-3/4,-3/4,-3/4\). The exact full-algebra norm is \(11/2\). By contrast the largest individual Pauli amplification is four and the product of the three individual gate bounds is eight. The inverse attains \(11/2\) without being a physical channel.

Figure~\ref{fig:inverse} compares the three amplification constants on short intervals.

\begin{figure}[!htb]
\centering
\includegraphics[width=.99\linewidth]{figures/interval-inverse.pdf}
\caption{Conditioning at uniform \(r=2\). (A) For two sites, adding the absolute values of the merged coefficients gives \(11/2\); taking only the largest individual Pauli amplification would give four. (B) Each constant is divided by the product of the individual gate bounds, \(2^{m+1}\). At even lengths the whole-algebra norm (circles) lies between the Pauli and gatewise values. At odd lengths all three coincide. Only the listed interval lengths are plotted; \(r=2\) makes the inverse nonphysical.}
\label{fig:inverse}
\end{figure}

For uniform \(r\), the restriction of \(E_r^{-1}\) to \(\A_I\) is \(E_I^{-1}\). For a linear difference \(L\) of adjoint endpoints, denote by \(\|L\|_I\) the supremum of its output operator norm over unit observable inputs on \(I\). Right composition with the support-preserving inverse obeys
\[
 \norm{L}_I\le\norm{L E_r^{-1}}_I\le C_I\norm{L}_I .
\]
The first inequality uses contractivity of \(E_r\); the second uses the proposition. This is only a conditioning statement. It does not physically implement the inverse, prove \(C_I\) optimal for \emph{differences of channels}, or make \(G E_r^{-1}\) completely positive for an adjoint endpoint \(G\).

\Needspace{11\baselineskip}
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis and critique. GPT-6.2 Astra Ultra assisted with the text and figures. Gemini Neon High reviewed the mathematical presentation and layout. The results are presented with written proofs. No human proof verification or formalization is claimed.

\Needspace{18\baselineskip}

\end{document}